\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
  a4paper,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{setspace}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[OT1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[expansion=false]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  % disable illegal ligatures
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={Finite Exact Integer Polynomial Coverage for Cyclic Klein Cubic Equations: Existence and Explicit Constructions},
  pdfauthor={Mite Wang},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Finite Exact Integer Polynomial Coverage for Cyclic Klein Cubic
Equations: Existence and Explicit Constructions}
\author{Mite Wang}
\date{26 December 2026}

\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\begin{document}
\maketitle
\begin{abstract}
We consider the homogeneous cyclic cubic equation
\(\sum_{i\bmod n}x_i^2x_{i+1}=0\) in ordered integer variables. For
every fixed \(n\ge4\), we establish that its integer zero set is a
finite union of images of polynomial maps with integer coefficients and
unrestricted integer parameters. In particular, the output is attained
in the original coordinate order and at the original integer scale,
without post-generation division, normalization or rejection. The proof
gives a uniform construction of rational solution directions for even
arities and for odd arities at least eleven, together with separate
arithmetic constructions for the five-, seven- and nine-variable cases.
A finite exact integer cover is obtained from the direction families
using Grechuk's simultaneous-divisibility theorem. We provide
explicit formula catalogues for arity six and arities eight through nineteen,
and a finite generator for each fixed arity at least twenty, with separately
documented coverage proofs, computational implementation, and
formal verification. Low-arity
formula materialization, practical optimization and full formalization
remain distinct tasks. The existence theorem is distinct from the
practical size of the resulting formulas and from full formalization.
\end{abstract}

\setstretch{1.0}
\section{Introduction}\label{introduction}

A polynomial Diophantine equation may admit infinitely many integer
solutions and yet resist any finite description by polynomial formulas.
In this paper we investigate a structured homogeneous cyclic family. For
each fixed integer \(n\ge4\), put
\[F_n(x_0,\ldots,x_{n-1})=\sum_{i\in\mathbb Z/n\mathbb Z}x_i^2x_{i+1}.\]
Our scope is the step-one cyclic shift. All coordinates and parameters
are integers, including zero and negative integers. A solution is an
ordered tuple: cyclic rotation is allowed in a construction only if the
coordinate order is restored in its output.

\textbf{Definition (exact finite polynomial coverage).} An equation has
exact finite polynomial coverage if there are finitely many maps
\(P_j\in\mathbb Z[t_1,\ldots,t_{r_j}]^n\) such that
\[\{x\in\mathbb Z^n:F_n(x)=0\}=\bigcup_j P_j(\mathbb Z^{r_j}).\] The
identity asserts both soundness for all unrestricted integer parameters
and surjectivity onto all integer solutions. Rational direction
coverage, normalization after generation, and a fit to a finite set of
computed examples are not substitutes for this equality.

\textbf{Main theorem.} For every fixed \(n\ge4\), the integer zero set
of \(F_n\) has exact finite polynomial coverage. The proof treats even
arities directly, establishes a uniform rational direction construction
for odd \(n\ge11\), and closes the exceptional odd arities 5, 7 and 9
separately. The simultaneous-divisibility theorem of Grechuk is an
essential cited input for the conversion of direction families into
exact integer polynomial families. The theorem does not itself give a
small practical atlas for every arity.

This study was inspired by the simultaneous-divisibility theorem in
Bogdan Grechuk's \emph{Polynomial parametrizations for two classes of
Diophantine equations} (Hexagon 2610.00569v3, Theorem 6.1). In our
earlier work (Hexagon 2612.02838v3, Theorem 80), we combined that
theorem with our nine-parameter direction construction to obtain the
integer parametrization result for five cubes whose sum is zero. On
16 December 2026, Grechuk shared a research note in which he applied
this approach to the five-variable Klein equation. This exchange
prompted our exploration of the cyclic Klein equation for arbitrary
numbers of variables and led to the unified framework developed here.
Section 8.12 of his later survey, \emph{A systematic approach to
Diophantine equations: open problems} (arXiv:2404.08518v13), also records
the five-variable existence result. We thank Grechuk for his
inspiration and the mathematical exchange.

A common idea in these investigations is to separate polynomial
direction constructions from exact integer quotient transport. In
the cyclic equation we bring polarization and secant constructions
into this framework, developing methods suited to the structure of
each arity. Even arities use independent supports and a one-coordinate
correction; higher odd arities use cyclic sign windows and rational
isotropy of quadratic forms. Five, seven and nine variables require
different preparation transformations and arithmetic constructions.
The resulting direction families are then transported to exact
integer polynomial covers by Grechuk's simultaneous-divisibility
theorem. In this way we obtain a unified existence theory for every
fixed arity in the stated range and study the construction and
optimization of explicit formulas.

The study uses three levels of construction. The existence theorem asks
only that finitely many fixed integral polynomial families exist. The
explicit-construction level requires the actual families, or a fully
specified finite construction of those families together with rigorous
coverage. The optimization level additionally asks whether the number of
maps, effective parameters, computation size, and inverse cost can be
reduced to practical values. Formal verification is an independent
dimension: an identity verified in Lean, a finite certificate checked in
Lean, and a fully formalized all-target theorem are different
assertions. This first version reports those dimensions separately
rather than using a single success percentage.

\section{Outline of the proof}\label{outline-of-the-proof}

We first derive a universal zero-coordinate direction atlas and a method
of joining rational zeros by a secant operation. The latter converts
independent-support decompositions into a nonzero multiple of the
target. An elementary one-coordinate correction suffices for even
arities. For sufficiently large odd arities, an appropriate cyclic
rotation gives an indefinite rational quadratic cut; Meyer's theorem and
a separate eleven-variable rank-four center handle the cut. The small
odd cases require specific finite preparation and arithmetic arguments.
Finally, the cited simultaneous-divisibility theorem transforms each
fixed family of directions into finitely many exact integral polynomial
maps. This last step is crucial because it removes the necessity of
dividing the resulting values after generation.

\section{A uniform finite direction
cover}\label{a-uniform-finite-direction-cover}

We index variables by \(\mathbb Z/n\mathbb Z\). Introduce the polar
expression \[D(A,B)=\sum_i(2A_iA_{i+1}B_i+A_i^2B_{i+1}).\] It is
quadratic in A and linear in B, and direct expansion gives
\[F_n(P+Q)=F_n(P)+F_n(Q)+D(P,Q)+D(Q,P).\] If P and Q are zeros of F,
then \[S(P,Q)=D(P,Q)Q-D(Q,P)P\] is again a zero, as follows by applying
the expansion to a linear combination of P and Q. The map S is
homogeneous of degree two in each of its vector arguments. If X=P+Q is
also a zero, then \(D(Q,P)=-D(P,Q)\) and hence \(S(P,Q)=D(P,Q)X\). We
call the decomposition nondegenerate when \(D(P,Q)\ne0\). Since
\(F_n(X-P)=0\) and \(D(P,P)=3F_n(P)=0\), one also has
\(D(P,Q)=D(P,X)=D(X,P)\) on such a decomposition.

\subsection{Points with a vanishing
coordinate}\label{points-with-a-vanishing-coordinate}

For a fixed n, first consider every independent set of the cyclic graph
(no adjacent selected vertices). Assign free integer coordinates on it
and put all other coordinates equal to zero. Each resulting linear map
is a zero of F identically.

There is a second family, indexed by one fixed cyclic position j. Let r
have \(r_j=r_{j+1}=0\) and independent integer coordinates elsewhere.
Write \(A=r_{j-1}^2\) and set
\[V_i=A r_i\quad(i\ne j),\qquad V_j=-F_n(r).\] Because the successor of
j is zero, the only nonzero monomial involving its variable is linear in
that variable. Consequently, \[F_n(V)=A^3F_n(r)-A^2 r_{j-1}^2F_n(r)=0.\]
All coordinates of V are homogeneous integral polynomials of degree
three; the identity also holds at A=0.

Let Q be any nonzero rational zero of F with a vanishing coordinate. If
its support is independent, the first family supplies its direction.
Otherwise choose the last vertex j of a maximal consecutive run of at
least two nonzero coordinates. Then \(Q_{j+1}=0\) and \(Q_{j-1}\ne0\).
Taking r to be Q with its jth coordinate replaced by zero gives
\(F_n(r)=-A Q_j\), so the second family evaluates to \(AQ\). Clearing
the denominators of its input preserves the direction by homogeneity.
This produces a fixed finite collection of genuine polynomial directions
for all points with a zero coordinate, without imposing a bound on their
heights.

\subsection{Even arities}\label{even-arities}

Assume X is a rational zero with all coordinates nonzero. Define
\(G_i=X_{i-1}^2+2X_iX_{i+1}\). The G\_i cannot all vanish, since
multiplying their zero equations would give \(1=(-2)^n\). When n is
even, perform a cyclic rotation so that an even position has nonzero
gradient. Let E be the even-position independent set, and put
\(J=E\setminus\{0\}\). Choose P supported on E and set \(P_0=X_0\),
\(P_j=X_j+u_j\) for j∈J. Then F(P)=0 and Q=X−P has Q0=0. A direct
expansion gives
\[F_n(Q)=\sum_{j\in J}(a_j u_j^2-c_j u_j),\qquad a_j=X_{j+1}\ne0,\quad c_j=X_{j-1}^2\ne0.\]
Let \(P^{(0)}\) be the parity projection with coordinates \(X_j\) on
\(E\) and zero elsewhere, and define
\(a_0=D(X,P^{(0)})=\sum_{j\in E}G_jX_j\). At u=0 the cut is satisfied,
and on the cut \(D(P,Q)=D(X,P)=a_0+\sum_{j\in J}G_j u_j\). If \(a_0\) is
nonzero, take the zero correction. Otherwise, some j∈J has \(G_j\ne0\):
if not, the nonzero even gradient could only be at 0, which would give
\(a_0=G_0X_0\ne0\). For such a j, take \(u_j=c_j/a_j\) and set the other
corrections to zero. The cut still vanishes and
\(D(P,Q)=G_jc_j/a_j\ne0\). Thus every all-nonzero rational zero has a
nondegenerate decomposition with P independently supported and Q having
a zero coordinate.

\subsection{Odd arities: the sign
window}\label{odd-arities-the-sign-window}

Let n=2m+1≥11, and let X again have no zero coordinates. The signs of X
are mixed because otherwise the monomials of F all have the same strict
sign. We seek a cyclic rotation in which \(E=\{0,2,\ldots,n-3\}\)
contains a nonzero gradient, while the coefficients \(X_{j+1}\) for
\(j\in J=E\setminus\{0\}\) have both signs.

In the cyclic order with step two (which is a permutation of the
positions since n is odd), a rotation starting at a has E-window
{[}a,a+m−1{]}. Its J-successor window is {[}a+m+2,a+2m{]}. Suppose that
no rotation has the two desired properties. Fix an index k with nonzero
gradient in the step-two order. The E-windows that contain k begin at
k−m+1 through k. Their J-successor windows range in succession from
{[}k+3,k+m+1{]} to {[}k+m+2,k+2m{]}. Each is monochromatic in sign by
the assumption and consecutive windows overlap. Hence their union, all
positions except \{k,k+1,k+2\}, has one sign. The minority sign is
present, so its positions are contained in this three-element set.
Repeating the argument for every nonzero-gradient position l gives the
same majority sign (the complements intersect since n−6\textgreater0).
Fix a minority position j. Every nonzero-gradient index l must satisfy
j∈\{l,l+1,l+2\}; there can be at most three. However, in the original
cyclic order at least n−6 adjacent directed edges have two majority-sign
endpoints, since at most three vertices are in the minority. Each such
edge i→i+1 has \(G_i=X_{i-1}^2+2X_iX_{i+1}>0\). Since n−6≥5, this
contradicts the upper bound of three. The sought rotation therefore
exists.

\subsection{The rational cut for odd
arities}\label{the-rational-cut-for-odd-arities}

Use this rotation and choose P with \(P_0=X_0\), \(P_j=X_j+u_j\) on J,
and all other coordinates zero. Then P is a zero of F and Q=X−P has a
zero coordinate at 0. Expanding the cut yields
\[F_n(Q)=f(u)=\sum_{j\in J}(a_j u_j^2-c_j u_j)+e,\] where
\(a_j=X_{j+1}\), \(c_j=X_{j-1}^2\), and \(e=X_{n-2}^2X_{n-1}\).
Homogenize:
\[f_h(u,t)=\sum_{j\in J}a_j u_j^2-t\sum_{j\in J}c_j u_j+et^2,\]
\[L(u,t)=G_0X_0t+\sum_{j\in J}G_j(X_jt+u_j).\] The sign-window
construction makes the diagonal block of f\_h nondegenerate and
indefinite, and L is a nonzero linear form. We require a rational zero
of f\_h with t≠0 and L≠0.

For n≥13, the rank of f\_h is at least \textbar J\textbar≥5, and its
nondegenerate quotient is indefinite. Meyer's theorem guarantees a
rational isotropic vector in that quotient. Lifting and splitting a
hyperbolic pair e1,f1, with both quadratic values zero and their polar
pairing one, gives the parametrized null patch \(e_1+w-f_h(w)f_1\) for w
in the orthogonal complement W. Its restricted form has rank at least
three, even if W includes the radical. Any nonzero linear functional has
nonzero restriction as a polynomial on this patch: its constant, linear
and quadratic parts would otherwise force it to vanish on e1, W and f1.
The restrictions of t and L are therefore nonzero polynomials. Over the
infinite field \(\mathbb Q\) one can choose w avoiding the zeros of
their product. Rescaling to t=1 produces an affine cut f=0 with
\(D(P,Q)=L(u,1)\ne0\).

For n=11 the rank is either five or four. Rank five is covered by the
same argument. In rank four the Schur complement is zero,
\[e-\sum_{j\in J}c_j^2/(4a_j)=0.\] The rational center
\(u_j=c_j/(2a_j)\) solves f=0. Its polar value is
\[\begin{aligned}D(P,Q)=D(P,X)&=X_0^2X_1+\sum_{j\in J}a_j(X_j+c_j/(2a_j))^2\\ &=X_0^2X_1+\sum_{j\in J}(a_jX_j^2+c_j X_j)+e\\ &=-X_{n-1}^2X_0\ne0.\end{aligned}\]
In the second line we used the Schur complement equality; that line
contains exactly the original monomials except the wraparound edge.
All-nonzero X makes the last expression nonzero. This closes the
degenerate eleven-variable case without assuming the existence of a
rational zero of an arbitrary indefinite rank-four form.

\subsection{Integer direction atlas and exact coverage
transport}\label{integer-direction-atlas-and-exact-coverage-transport}

For each fixed admissible n take finitely many rotations, the indicated
independently supported P map, and the finite Q maps constructed in the
zero-coordinate argument. Compose their polynomial outputs with S and
undo the rotation. All outputs satisfy F identically. The rational
decompositions above can be cleared independently to integral inputs,
because the maps into the P and Q directions and S are multihomogeneous.
Every nonzero rational target in the scope thus occurs in the direction
of one of the fixed integer polynomial maps D. Include the
zero-coordinate maps themselves. If X is a primitive integer solution,
this gives integer input t and \(D(t)=kX\ne0\), where k is an integer by
Bézout's identity for the coordinates of X.

We now use the simultaneous-divisibility theorem of Grechuk (version 3,
Theorem 6.1) only at exponent one. For each D it supplies finitely many
polynomial tuples \((m,t,R)\) in unrestricted integer parameters with
\(D(t)=mR\) identically, whose projection to \((m,t)\) covers all
simultaneous divisibility pairs. Ignore tuples in which m is the zero
polynomial. Since \(F_n(D(t))=m^3F_n(R)\) and the parameter polynomial
ring over the integers is an integral domain, each remaining tuple
satisfies \(F_n(R)=0\) identically. This is true even when an individual
parameter evaluation makes m vanish.

At the given primitive target X, take the pair \((m,t)=(k,t)\) supplied
by the direction construction. Because k≠0 all divisions in the target
identity uniquely prescribe R=X, and projection coverage ensures that
the tuple attains the prescribed pair. Multiplication of the output by
one additional unrestricted integer parameter covers every nonprimitive
solution at original scale, and zero is included. Hence the solution set
for every even n≥4 and odd n≥11 is a finite union of unrestricted
integer-coefficient polynomial families. This establishes an existence
theorem; it does not provide a practical count for the quotient maps
produced by the cited theorem. The exceptional odd arities 5, 7 and 9
require separate arguments.

\section{The five-variable case}\label{the-five-variable-case}

The five-variable equation is the starting point of the approach
described above. Grechuk's research note and Section 8.12 of his survey
give the existence result for this problem. This section presents the
finite polynomial direction construction and uses the
simultaneous-divisibility theorem to obtain exact integer coverage,
providing a methodological basis for the subsequent arities.

Write
\[F(x,y,z,t,s)=x^2y+y^2z+z^2t+t^2s+s^2x,\qquad D(A,B)=\nabla F(A)\cdot B.\]
For two true points set \(S_A(B)=D(A,B)B-D(B,A)A\). Polarization gives
\(F(S_A(B))=0\) and \(S_A(S_A(B))=D(A,B)^3B\). The map is homogeneous of
degree two in each argument. We use the true centers
\[Q(a,b)=(a,1,-a(a+b^2),0,b),\qquad C(u,v)=(0,u,0,v,0).\]

\textbf{Lemma 5.1 (first preparation).} For any primitive full-support
integral solution, after a rotation there is one center \(Q(a,b)\) with
integral \(a,b\) such that the first secant has a nonzero inverse scale,
and its primitive representative \((x,y,z,t,s)\) has full support, is
nonsingular modulo \(11\), satisfies \(\gcd(x,z,ts)=1\), and avoids the
four equations
\[\begin{gathered}A_*=z^5+sx^4-4zs^3x=0,\quad B_*=s^7+128x^5z^2=0,\\ L_1=z^4-4xs^3=0,\quad L_2=x^4-4zs^2x=0.\end{gathered}\]

\emph{Proof.} Rotate the original point so \((G_y,G_s)\ne(0,0)\), where
\(G=\nabla F\); if every gradient component vanished, multiplying the
five identities \(x_{i-1}^2=-2x_ix_{i+1}\) would give \(1=(-2)^5\). Put
\(c=-a(a+b^2)\) and
\[\begin{aligned}U=D(Q,P)&=(2a+b^2)x+(a^2+2c)y+z+c^2t+2abs,\\ V=D(P,Q)&=G_xa+G_y+G_zc+G_sb.\end{aligned}\]
The first and third coordinates of \(P'=S_Q(P)\) are \(x'=xU-aV\),
\(z'=zU-cV\). For a prime \(p\ge5\), if \((x,z)\not\equiv(0,0)\) then
\(cx'-az'=(cx-az)U\) is a nonzero polynomial over \(\mathbb F_p\), since
\(U(0,b)=xb^2+z\). If both \(x,z\) vanish, \(V=s^2a+y^2c+t^2b\) is
nonzero because the original point is primitive, and then at least one
of \(x',z'\) is nonzero as a polynomial. Each degree in each of \(a,b\)
is at most four; consequently they cannot both vanish at every pair in
\(\mathbb F_p^2\).

At \(2,3,11\) the following finite lemma is used. Enumerate the nonzero
projective zeros of \(F\) in \(\mathbb F_p^5\), normalizing the first
nonzero coordinate to \(1\), and test every pair
\((a,b)\in\mathbb F_p^2\). Accept when
\[(x',z',t's')\not\equiv(0,0,0)\pmod p,\] with the additional
requirement \(G(P')\not\equiv0\) for \(p=11\). The respective numbers of
input points are \(15,40,1464\); the only unhandled point is
\((1,3,9,5,4)\) at \(11\). For that point enumerate all \(11^4\) lifts
modulo \(121\) with first coordinate \(1\), without imposing any extra
equation. Successively try \((a,b)=(1,6),(2,4),(2,10),(3,1),(4,10)\);
accept if \(11\Vert U\) and all entries of \(P'\) are divisible by
\(11\), and the test above holds for \(P'/11\) modulo \(11\). The
remaining counts after these five trials are \(2541,441,76,12,0\). The
computation consists only of the stated finite nested loops and the
displayed formulas (Supplement A.1,
\textless supplements/A1/check\_finite.cjs\textgreater{} and its log).
Multiplying the input by a local unit changes the secant by a unit
square. This proves the necessary local assertion even when the original
representative has a different normalization. By the Chinese remainder
theorem prescribe the conditions for these primes and for all primes
dividing the original \(xt\).

We now prove that the complex common zero set of \(x'\) and \(z'\) is
zero-dimensional. If \(V\ne0\), then either \(U=0\) and \(a=c=0\), or
\(cx=az\). On \(a=0\) the common zero condition requires \(xb^2+z=0\).
On the other branch \(a+b^2=-z/x\) with \(a\ne0\), substitute this
relation in \(x'/a\); its odd part in \(b\) is exactly \(-t^2b\), hence
it is not identically zero. If \(V=0\) at a common zero, then \(U=0\).
When \(G_z=0\), the condition \(V=0\) is an empty set or an affine line,
since \((G_y,G_s)\ne(0,0)\). On a line with constant \(a\ne0\), the
coefficient of \(b^4\) in \(U\) is \(ta^2\); if \(a=0\), \(U=xb^2+z\);
on a line \(b=\lambda a+\mu\), the term \(tc^2\) has a unique
highest-degree contribution. Thus \(U\) is not identically zero on the
line. When \(G_z\ne0\), solve \(V=0\) for \(c=\alpha a+\beta b+\gamma\).
Its remaining cubic equation is \[a^2+ab^2+\alpha a+\beta b+\gamma=0.\]
After this substitution \(U\) has degree at most two and is nonzero: if
\(\beta=0\) its \(b^2\) coefficient is \(x\), and if \(\beta\ne0\) its
two linear coefficients \(2x+2\alpha(y+t\gamma)\) and
\(2\beta(y+t\gamma)\) cannot both vanish. If the cubic is irreducible
this proves there is no common curve. Otherwise it has an affine linear
factor whose highest term divides \(ab^2\); the only possibilities are
constant \(a\) or constant \(b\). Substitution excludes the latter and
forces \(a=0,\ \beta=\gamma=0\) in the former. On \(a=0\), \(U=xb^2+z\)
again. On the remaining branch \(a=-b^2-\alpha\), the coefficient of
\(b^3\) in \(U\) is \(-2s\ne0\). This completes the zero-dimensional
assertion.

The map \((a,b)\mapsto(z'/x',s'/x')\) is dominant: along \(a=0\) its
first coordinate is \(z/x\) with transverse derivative
\((G_y+G_sb)/x^2\), whereas its second coordinate is
\[\frac{s}{x}-\frac{b(G_y+G_sb)}{x(xb^2+z)},\] which is nonconstant. Its
Jacobian is therefore not identically zero. The four homogeneous
exclusions in the lemma and the nonvanishing of \(x',z',s'\) are proper
algebraic conditions on these two ratios. Also \(U\) is nonzero (its
highest terms include \(tc^2\)), \(t'=tU\), and \(y'=yU-V\) has a
nonzero \(b^4\) coefficient as a polynomial in \(a,b\). Thus all extra
exclusions are proper.

Choose \(a\) in its prescribed progression avoiding the finitely many
first coordinates of the common complex zero set and the finitely many
exceptional fibers of the foregoing exclusions. The two polynomials in
\(b\) are now relatively prime over \(\mathbb Q\), so an integer linear
combination of them with polynomial coefficients is a nonzero constant.
Only primes dividing this constant can be new common primes. At any such
new prime we have \(p\nmid xt\), \(p\ge5\); if \(a\not\equiv0\) then the
\(b^4\) coefficient of \(x'\) is \(xta^2\), otherwise \(x'=x(xb^2+z)\).
We may avoid simultaneous vanishing at that prime. A second CRT,
followed by avoidance of finitely many integer roots, gives one integral
\(b\). The nonzero scale and the four exclusions survive primitive
normalization. At each prime the designated output coordinates attain
the minimum valuation (with the prescribed extra division at the
singular ray modulo \(11\)), giving the stated primitive gcd and
nonsingularity. Normalization here is only a choice of a direction in
the existence proof, and is not an operation in the final polynomial
map. \(\square\)

\textbf{Lemma 5.2 (second preparation).} At the point supplied by Lemma
5.1, define \(d_0=zu^2+sv^2\), \(J=(2yz+x^2)u+(2ts+z^2)v\). Then
\[S_{C(u,v)}(P)=(d_0x,Y_0,d_0z,T_0,d_0s),\] where \[\begin{aligned}
Y_0&=-(yz+x^2)u^2-(2ts+z^2)uv+ysv^2,\\
T_0&=ztu^2-(2yz+x^2)uv-(ts+z^2)v^2 .
\end{aligned}\] There is a primitive integral pair \((u,v)\) with
\(ud_0\ne0\) such that \(Y_0,T_0\) are nonzero, relatively prime and
square-free, \(Y_0\) is odd, and either \(T_0\equiv2\pmod4\) or
\(T_0\equiv Y_0\pmod4\). Moreover, with \(r=T_0/Y_0\),
\(\sigma=d_0s/Y_0\) and \(f(T)=T^4-4r^2T+1/r\), any odd prime
\(p\nmid Y_0T_0\) at which \(-r\) is a nonsquare has \(\sigma\) not a
repeated root modulo \(p\).

\emph{Proof.} The discriminants of the two binary forms are \(L_1,L_2\)
by the equation \(F=0\). They have no common complex projective root.
With \(d_0=0\), a common root forces \(J=0\) and
\[z(2ts+z^2)^2+s(2yz+x^2)^2=A_*=0,\] contrary to preparation. With
\(d_0\ne0\), both new coordinates zero in the true secant imply
\(s^2x=0\). Neither form is identically zero modulo a prime: if \(Y_0\)
is zero as a polynomial, its coefficients give \(ys=0\), \(yz+x^2=0\),
\(z^2+2ts=0\), and \(F=0\) then forces \(x=z=ts=0\); for \(T_0\) use
\(zt=0\), \(2yz+x^2=0\), \(ts+z^2=0\). This contradicts
\(\gcd(x,z,ts)=1\).

Suppose an odd \(p\nmid Y_0T_0\) has \(-r\) nonsquare and \(\sigma\) a
multiple root. Then \(\sigma^3=r^2\) and \(\sigma\ne0\), so
\(d_0s\ne0\). Completing the squares in the second secant equation (as
in Lemma 5.3 below) gives, on its representative \((x,y_0,z,t_0,s)\)
with \(y_0=Y_0/d_0\), \(t_0=T_0/d_0\),
\[2xy_0=-s^2,\qquad 2zt_0=-y_0^2,\qquad s^3=t_0^2y_0.\] All displayed
variables are units. The first two determine \(y_0,t_0\) uniquely and
imply \(p\mid B_*\). If \((y_0,t_0)\ne(y,t)\) then the direction
\((u:v)\) is uniquely determined by their difference. If they agree then
\(J=0\) excludes at most one slope unless \(J\) is identically zero. In
the latter case the three displayed equalities and \(J=0\) imply every
original gradient component is zero. Multiplying them gives \(p\mid33\).
Nonsingularity modulo \(11\) excludes that prime, and modulo \(3\) a
putative multiple root yields \(f(\sigma)=1/r\ne0\). Thus at most one
extra slope at each of finitely many odd primes is excluded.

Let the prescribed set of primes contain \(2,3,11\) and all prime
factors of \(B_*L_1L_2\) and the nonzero resultant of the forms. At each
\(p\ge5\) remove at most four slopes from the two forms and one from the
multiple-root condition, fewer than \(p+1\). At \(3\), if no slope makes
both forms units, their roots must be two disjoint pairs of distinct
simple roots; choose a simple root of \(T_0\) and lift so
\(v_3(T_0)=1\). At \(2\), take \(u=1\). If \(x\) is odd, \(v\equiv yz\)
gives \(Y_0\) odd and \(T_0\) even, with the derivative of \(T_0\) in
\(v\) odd, so arrange \(T_0\equiv2\pmod4\). If \(x\) is even, \(z\) is
odd (otherwise \(F=0\) and \(\gcd(x,z,ts)=1\) conflict); take
\(v\equiv1-y\). Both values are odd, and the derivative of \(T_0-Y_0\)
in \(v\) is odd, so they can be made equal modulo \(4\). These
assertions use only \(F=0\) modulo \(2\).

Combine these residues and necessary prime powers by CRT into a
primitive vector \(\mathbf a\) and modulus \(M\). Such a primitive lift
exists: fix a nonzero first coordinate and make the second a unit at the
prime divisors of the first that do not divide \(M\). Choose
\(\mathbf b\) with \(\det(\mathbf a,\mathbf b)=1\). Restrict the slope
to \(\mathbf a+Mn\mathbf b\). At every prime outside the prescribed set,
the slope is injective as a function of \(n\) modulo \(p\), the forms
have no common root, and their roots are simple. Hence at most four
classes modulo \(p^2\) are forbidden. The finite products of allowed
densities have a common lower bound \(\delta>0\) because
\(\sum_p4/p^2<\infty\). Apart from finitely many roots, both absolute
quadratic values on \(1\le n\le N\) are at most \(c^2N^2\) for some
fixed \(c>0\). The number excluded by primes \(p>B\) is bounded by
\[4N\sum_{p>B}\frac1{p^2}+4\pi(cN).\] Choose \(B\) large and then \(N\)
large, using \(\pi(cN)=o(N)\), so this is less than half the surviving
finite-sieve count. This proves infinitely many admissible choices, from
which \(ud_0=0\) can be excluded. No higher-degree squarefree-value
conjecture is used. \(\square\)

\textbf{Lemma 5.3 (one global quartic norm).} Write the second point as
\((x',Y_0,z',T_0,s')\), set \(r,\sigma,f\) as above, and
\[X=2x'/Y_0+\sigma^2,\qquad Y=1+2rz'/Y_0.\] Completing squares yields
\(Y^2+rX^2=rf(\sigma)\). If \(v_2(r)=1\), the reciprocal
\(rT^4f(1/T)=T^4-4r^3T^3+r\) is Eisenstein at \(2\); otherwise
\(r\equiv1\pmod4\) and \(f(T+1)\) is Eisenstein. Thus \(f\) is
irreducible over \(\mathbb Q\) and \(-r\) is nonsquare. Let
\(K=\mathbb Q(\theta)\) with \(f(\theta)=0\), and \(E=\mathbb Q(j)\)
with \(j^2=-r\). The absolute norm of \(\beta=\sigma-\theta\) is
\(f(\sigma)\), an \(E/\mathbb Q\) norm (since \(N_E(j)=r\)). We claim
that for some \(\lambda\in\mathbb Q^\times\) there exists \(Z\in K[j]\)
satisfying \[Z\bar Z=\lambda\beta,\] where the quadratic algebra is
allowed to split.

At a prime dividing \(T_0\) we have \(v_p(r)=1\) and the reciprocal
polynomial gives \(v_p(\theta)=-1/4\). From
\[-r=(1-4r^3\theta)/\theta^4\] we see that \(-r\) is a square in the
local extension; this includes \(p=2\), since \(v_2(4r^3\theta)>2\). At
\(2\) in the other case \(\theta\) is a unit with residue \(1\) in
\(\mathbb F_2\), and the quadratic extension is generated by
\(Z^2-Z+r^3\theta\), irreducible and separable modulo \(2\), so it is
unramified. The parity of \(F\) when \(Y_0,T_0\) are odd forces
\(x',s'\) even, hence \(\beta\) is a unit. Any odd \(\lambda\) suffices
there.

At an odd prime dividing \(Y_0\), \(v_p(r)=-1\). The Newton polygon of
\(f\) has vertices \((0,1),(1,-2),(4,0)\); its slopes \(-3,2/3\) give
one linear and one totally ramified cubic component. In the linear
component choose the unit residue of \(\lambda\) so that
\(\lambda\beta\) is a norm: multiplication by powers of \(r\), itself a
norm, adjusts to a unit and the residue must be square. In the cubic
component the norm down to \(\mathbb Q_p\) is the total norm
\(\lambda^4 f(\sigma)\) divided by the norm from the linear component,
and is thus an \(E\) norm. Scale in the cubic field by powers of \(r\)
and squares to obtain a unit, possible since \(v_L(r)=-3\) and
\(\gcd(3,2)=1\). Its norm has residue the cube of its own residue; if
the cube is a square in \(\mathbb F_p^\times\), so is the residue. This
gives the local norm condition also in the cubic component, including at
\(p=3\).

At any remaining odd prime, \(r\) is a unit. The local quadratic
extensions split or are unramified. If \(\beta\) has a positive
valuation, \(\sigma\) is a root modulo \(p\), and by Lemma 5.2 it is
simple whenever \(-r\) is nonsquare. Only the corresponding degree-one
component can have a positive valuation; its valuation equals that of
\(f(\sigma)\) and hence is even. This suffices for a local norm when
\(\lambda\) is a unit. At real places the quadratic algebra splits if
\(r<0\); for \(r>0\) the quartic has at most two real roots, and
\(f(\sigma)>0\) ensures all \(\sigma-\theta\) at real embeddings have
the same sign. Fix the sign of \(\lambda\) accordingly.

Choose \(\lambda\) equal to this sign times a new odd prime \(\ell\).
Impose the required unit residues at primes dividing \(Y_0\) and
arbitrary unit residues at those dividing \(T_0\). In addition require
\(-T_0Y_0\) to be square modulo \(\ell\). If \(T_0\) is even, its
square-free property allows the quadratic symbol to be changed by
varying \(\ell\) modulo \(8\) while fixing \(\ell\bmod4\); if \(T_0\) is
odd then \(-T_0Y_0\equiv3\pmod4\), and quadratic reciprocity allows the
symbol to be changed by varying \(\ell\bmod4\). Thus these are
compatible CRT requirements and Dirichlet's theorem gives \(\ell\). At
the new prime the quadratic algebra splits. All local norm assertions
now hold for the same \(\lambda\); Hasse--Minkowski over the number
field \(K\) applied to \(A^2+rB^2-\lambda\beta C^2=0\) gives the claimed
norm representation. In the nonsplit case a nontrivial solution has
\(C\ne0\), and in the split case the norm is surjective. \(\square\)

\textbf{Lemma 5.4 (fixed polynomial directions).} Multiplication of a
chosen \(Z\) in Lemma 5.3 by the norm-one element \((1+jR)/(1-jR)\),
with \(R\in K\), allows \(Z_3\ne0\) and
\[Z_2/Z_3=a+jb,\quad Z_1/Z_3=c+jd,\quad Z_0/Z_3=e+j\eta,\qquad b\ne0.\]
Put \[\begin{aligned}
m&=2rb,\quad e=-2r^2-ac-rbd,\quad k=a^2+rb^2+2c,\\
p&=1-r(8ar^2+c^2+rd^2+2ae),\quad K_0=p^2+m^2(re^2-k),\\
l&=4abm-m^2(4r^2k+2ce)-2dmp,\quad L=rl .
\end{aligned}\] Reducing the product \((Z/Z_3)(\bar Z/\bar Z_3)\) by
\(\theta^4=4r^2\theta-1/r\), its highest two coefficients are
\[4r^2+2(e+ac+rbd),\qquad -1/r+8ar^2+c^2+rd^2+2ae+2rb\eta.\] They
vanish, yielding precisely \(rm\eta=p\). Therefore
\[U=p-jm(\theta^3+(a+jb)\theta^2+(c+jd)\theta+e)=-jmZ/Z_3,\]
\[U\bar U=K_0-L\theta,\qquad L=\frac{rm^2\lambda}{Z_3\bar Z_3}\ne0,\quad K_0=L\sigma.\]
This last product identity also holds for arbitrary free \(r,a,b,c,d\)
in the formal algebra, on the open \(r\ne0\).

The multiplication matrix of \(U\) has a polynomial expression without
\(1/r\). Put \(H=-2jb\), \(P_2=H(a+jb)\), \(P_1=H(c+jd)\), \(u=p-jme\),
\(G=4r^2\), and define \[M_U=\begin{pmatrix}
 u&-H&-P_2&-P_1\\
 rP_1&u+GrH&-H+GrP_2&-P_2+GrP_1\\
 rP_2&rP_1&u+GrH&-H+GrP_2\\
 rH&rP_2&rP_1&u+GrH
\end{pmatrix}.\] In the rank-two coefficient algebra \(j^2=-r\), define
\(n_0+jn_1=(1+jq)^2\det M_U\) and \(D_0=1+rq^2\). The six-parameter
integer polynomial vector
\[W=(n_0-D_0K_0^2,\ 2D_0L^2,\ -n_1-rD_0l^2,\ 2rD_0L^2,\ 2D_0K_0L)\]
satisfies \(F(W)=0\). Indeed \(n_0^2+rn_1^2=D_0^2L^4 f(K_0/L)\) by the
norm identity, and substitution after division by the nonzero second
coordinate gives the completed-square equation. This is an identity on a
dense open, hence holds as an integer polynomial identity for every
parameter value, even those on which the intermediate denominators
vanish.

The element \(B_0=j\det(M_U)/L^2\) and \(Y+jX\) have the same nonzero
norm. Provided \(\eta_0=(Y+jX)/B_0\ne-1\), set
\[q=\frac{\eta_0-1}{j(\eta_0+1)}\in\mathbb Q,\qquad
\eta_0=\frac{(1+jq)^2}{1+rq^2}.\] Then \(W\) has the direction of the
second secant.

To justify simultaneous avoidance, extend scalars to an algebraic
closure and let the roots be \(\theta_1,\ldots,\theta_4\). In one
\(j\)-component \(Z\) has four nonzero values \(v_i\), and the conjugate
component has values \(w_i=\lambda(\sigma-\theta_i)/v_i\). The norm-one
twist gives independent general \(v_i\), because the four evaluations of
\(R\) are independent by interpolation, and each acts by a nonconstant
fractional linear transformation. The leading interpolation coefficients
are \(\sum v_i/f'(\theta_i)\) and \(\sum\theta_i v_i/f'(\theta_i)\),
with analogous expressions for the \(w_i\). Neither leading coefficient
is identically zero, and the two conjugate ratios are not identically
equal: the coefficient of \(v_i/v_k\) in their cross-product contains
the nonzero difference \(\theta_i-\theta_k\). Finally
\[B_0=\frac{j}{\lambda^2}\left(\prod_i v_i\right)\left(\frac{\bar Z_3}{Z_3}\right)^2\]
tends to zero as \(v_1\) tends to infinity with the other general values
fixed, so it cannot be identically the fixed nonzero value \(-(Y+jX)\).
All exclusions define proper algebraic sets in the four rational
parameters of \(R\). The density of \(\mathbb Q^4\) therefore permits
all to be avoided together. \(\square\)

Homogenize the six-input polynomial \(W\) to a fixed total degree using
a common-denominator parameter. This preserves its polynomial zero
identity. Homogenize the center descriptions if required and compose
\(S_Q\) after \(S_C\) after \(W\). Each inverse secant is nondegenerate
by the preparations, and bihomogeneity shows that replacing rational
auxiliary parameters and directions by integral representatives changes
only a nonzero common scale. The finite rotations then recover every
full-support rational direction. The common zero-layer lemma covers all
other directions. Applying the common simultaneous-divisibility lemma
gives the required finite integer polynomial cover at original order and
value. The earlier frozen construction can be expressed with ten
direction inputs and degree at most \(86\); this is not the input count
or degree of the as-yet unmaterialized exact quotient families.

\section{Seven variables: a finite word of reversible geometric
gates}\label{seven-variables-a-finite-word-of-reversible-geometric-gates}

For the seven-variable form write
\[F(X)=\sum_{i\bmod7}x_i^2x_{i+1},\quad
G_i(X)=x_{i-1}^2+2x_ix_{i+1},\quad L_X(h)=G(X)\cdot h.\] For a true
center \(c\), define \(C_c(X)=L_c(X)X-L_X(c)c\). Cubic polarization
gives \(F(C_c(X))=0\) and \(C_c(C_c(X))=L_c(X)^3X\). For an independent
support \(h\), let \(q_X(h)=\sum_i x_{i+1}h_i^2\) and
\[H_h(X)=q_X(h)X-L_X(h)h.\] This is identically a true point if \(X\) is
true. When \(q_X(h)\ne0\), the normalized reflection
\(X-L_X(h)h/q_X(h)\) is an involution and \(H_h(H_h(X))=q_X(h)^3X\). The
supports used below are
\[I=\{0,2,4\},\qquad J=\{0,2,5\},\qquad K=\{2,4,6\}.\] On a fiber
changing only an independent support, the difference \(h\) of two
solutions satisfies \(L_X(h)+q_X(h)=0\), so that if \(q_X(h)\ne0\) the
normalized reflection realizes the change. An idle step is possible over
every local field where the corresponding diagonal form is
nondegenerate: its linear tangent space has dimension at least two and
cannot be entirely isotropic in dimension three, so one can choose
\(L_X(h)=0,\ q_X(h)\ne0\).

\textbf{Lemma 7.1 (a coprime pair).} After a cyclic rotation and one
reversible center operation, every full-support rational true direction
has a primitive integral representative
\[X=(A,u,B,v,D,b_0,w),\qquad uv\ne0,\quad
\gcd(u,v)=1,\quad G_2(X)\ne0,\] with all seven coordinates nonzero.

\emph{Proof.} Start from a primitive integral representative rotated so
\(G_3(X)\ne0\) (the product of the all-zero gradient equations would
give \(1=(-2)^7\)). Choose the true center
\[c=(a,b,1,P,0,e,f),\qquad P=-a^2b-b^2-e^2f-f^2a.\] Write \(r=L_c(X)\),
\(h=L_X(c)\), \(Y=rX-hc\), \(u=X_1,v=X_3\). The leading cubic
\(P_3=-a^2b-e^2f-f^2a\) is irreducible; as a primitive linear polynomial
in \(b\), its coefficient \(a^2\) is relatively prime to its constant
\(f(e^2+fa)\). The leading term \(G_3P_3\) of \(h\) is irreducible,
hence \(h\) is irreducible. Nor does \(h\) divide \(r\): after replacing
\(P\) by its linear expression from \(h=0\), the remainder of the
quadratic form \(r\) cannot vanish identically. Otherwise, by
homogenization from \(c_2=1\) to the homogeneous hyperplane \(h=0\)
inside \(c_4=0\), this quadratic form would vanish on a hyperplane and
have rank at most two. Its restriction to the independent coordinates
\((1,3,5)\) has three nonzero diagonal entries \(X_2,X_4,X_6\), a
contradiction. Similarly \(M=uP-vb\) is irreducible, and substituting
\(P=(v/u)b\) into \(ur-bh\) gives a polynomial whose coefficient of
\(a^2\) at \(b=0\) is \(u^2\). Thus \(M\nmid Y_1\). The relation
\[P Y_1-bY_3=rM\] shows \(Y_1,Y_3\) have no common nonconstant factor: a
factor of \(r\) would have to divide \(h\) or both \(b,P\), which is
impossible; a factor of \(M\) cannot divide \(Y_1\). Their common zero
locus has codimension at least two.

All output coordinates and \(r\) are nonzero polynomials (at \(c=e_2\)
all but possibly coordinate 2 are nonzero, and the highest term
\(X_4P_3^2\) of \(r\) handles coordinate 2). If \(G_2(X)\ne0\),
\(c=e_2\) gives \(G_2(Y)=-v^2G_2(X)\). If \(G_2(X)=0\), expansion gives
\[G_2(Y)=h[-2r(ub+v+X_2P)+h(b^2+2P)],\] whose bracket at \(e_2\) equals
\(-2v^2\). Thus all needed nonvanishing conditions are proper.

Let \(S\) be the primes dividing both \(u,v\). At each \(p\in S\),
select the first available center from
\[e_1,\ e_3,\ e_1+e_6,\ e_1+e_5,\ e_0+e_3\] according to whether the
first available unit is \(X_0,X_2,X_5,X_4,X_6\). Substitution gives
\(Y_1\) or \(Y_3\) a unit. Each center can be approximated arbitrarily
closely over \(\mathbb Q_p\) within \(c_4=0\) by true centers with
\(c_2\ne0\). Respectively use: \(c_1=1,c_0=t,c_2=-t^2\) (and
additionally \(c_5=1\) for \(e_1+e_5\)); \(c_1=c_6=1,c_5=t,c_2=-t^2\)
for \(e_1+e_6\); \(c_3=1,c_2=t^2,c_5=t,c_6=-t^2\) for \(e_3\);
\(c_0=c_3=1,c_2=t\) and \(c_1+t c_1^2+t^2=0\) for \(e_0+e_3\), solved by
Hensel with unit derivative. Unspecified coordinates are zero.
Normalizing \(c_2\) to \(1\) preserves the condition that one of the two
output coordinates realizes the minimum valuation of the vector.

Choose \(\eta\in\mathbb Z[1/S]^4\) in all specified open neighborhoods
and outside the proper algebraic loci. Density of this localization in
the finite product follows from CRT after clearing sufficiently large
powers of the primes in \(S\); the remaining archimedean algebraic
exclusions can be avoided in the resulting arithmetic progressions. Let
\(N\) be the actual common prime divisors outside \(S\) of the two
output coordinates. At \(p\in N\), at least one of \(u,v\) is a unit:
\(c=e_2\) works if \(v\) is a unit, otherwise \(c=e_0+e_2\) works.
Choose one integral direction \(\delta\) so \(\eta+\delta\) has those
residues, and so the complex line \(\eta+t\delta\) does not meet the
codimension-two common zero set (bad directions lie in a proper
algebraic locus). Also preserve the nonidentical nonvanishing conditions
along that line. Clearing denominators supported at \(S\) leaves a
nonzero resultant for the two one-variable output polynomials. At its
primes outside \(S\), take \(t\equiv1\) for \(p\in N\) and \(t\equiv0\)
otherwise; at the primes in \(S\) take \(t\) sufficiently close to zero.
By CRT and avoidance of finitely many integer roots, this gives one
center. Primitive normalization (an inverse-side choice only) now has
the stated properties. \(\square\)

\textbf{Lemma 7.2 (simultaneous local preparations).} With the point
supplied by Lemma 7.1 let
\[K_0=\frac{w^4}{4u}+\frac{u^4}{4v},\quad E=\mathbb Q(\sqrt{-v/u}),\]
Here, if \(-v/u\) is a rational square, \(E\) denotes the split
quadratic algebra \(\mathbb Q\times\mathbb Q\) with product norm;
otherwise it is the quadratic field.

\[f_1(b)=\frac{K_0-wb^2-D^2b-v^2D}{u},\qquad
f_2(b)=\frac{K_0-wb^2}{u}.\] There is one rational reversible \(J,K\)
preparation, keeping \(u,v\), after which all coordinates are nonzero,
\(G_2\ne0\), and every completion of \(\mathbb Q\) has one parameter
\(b\) at which both \(f_i(b)\) are nonzero local norms from \(E\). When
\(E\) is a field the two quadratics may be chosen irreducible over
\(E\), distinct and relatively prime.

\emph{Proof.} The following local choices are in genuine fibers and can
be made in smooth open sets, avoiding the old tangent hyperplane,
vanishing coordinates and the subsequent vanishing of \(G_2\) as
required; nondegenerate conics below are not contained in an affine
line. Unused steps can be idle.

If \(p\mid v\), \(u\) a unit, the second term of \(K_0\) dominates and
\[f_2(0)=N_E\left(\frac{w^2}{2u}+\frac{u^2}{2v}\sqrt{-v/u}\right).\] The
relative difference \(f_1(0)/f_2(0)-1\) has valuation at least one for
odd \(p\), and at least \(3v_p(v)+2\) at \(2\); thus the quotient is
square.

If \(p\mid u\), \(v\) a unit, use the \(K\) fiber to make \(w'\) a unit.
With \(A,b_0\) fixed, the needed residue equation is
\[vB^2+b_0D^2+v^2D=-Aw'^2-b_0^2w'.\] If \(b_0=0\) solve linearly for
\(D\); otherwise completing squares gives a nondegenerate binary form
whose right side has a nonzero linear coefficient in \(w'\). For
\(p\ge5\) avoid at most two roots among unit residues, and for \(p=3\)
the two nonzero residues cannot both be roots since the linear
coefficient is nonzero. A nonzero value is represented smoothly by a
binary split or norm form over the finite field. At \(2\) the derivative
in \(D\) is odd. Hensel gives the open local choice. Now the first term
of \(K_0\) dominates, and \(f_1(0)/f_2(0)\) is square (the relative
difference at \(2\) has valuation at least \(v_p(u)+2\ge3\)).

At \(2\) with \(u,v\) units, the residue equation is
\[(1+w)A+(D+w)b_0+D=0,\] so \(D=w=1\) cannot occur. Use \(J\) to set
\(A\) even and choose \(b_0\) by this equation; the derivative in \(B\)
is odd. Use \(K\) to make both \(D,w\) even, again with odd derivative
in \(B\). The second term of \(K_0\) dominates and
\(f_1(0)/f_2(0)\in1+8\mathbb Z_2\).

At the real place the split case is automatic; otherwise use overall
sign to make \(u,v>0\) (this does not alter the norm conditions). If
\(w<0\) choose \(|b|\) large; if \(D<0,w>0\) take \(b=0\). In the
remaining case \(D,w>0\), if \(b_0>0\) the \(K\) reflection changing
\(D\) alone gives \(D'=-D-v^2/b_0<0\). If \(b_0<0\), the binary
quadratic part in \(B,D\) is indefinite; choose \(w'<0\) and a smooth
solution. All requirements are open.

Choose additionally a new odd prime \(p\) avoiding all original
coordinate factors and such that \(-v/w\) is a square modulo \(p\); this
follows from elementary quadratic prime selection. At \(J\) set \(A=0\)
modulo \(p\) and use the split binary form in \(B,b_0\) to obtain a
smooth point with \(b_0\) a unit. At \(K\) set \(B=D=w'=0\) modulo
\(p\); the derivative in \(w'\) is the unit \(b_0^2\). Take \(D=0\) and
\(B\) of valuation one. The equation then gives \(w'\) valuation one,
since the old \(A\) is divisible by \(p\) and \(u^2B\) is the only term
of valuation one apart from \(b_0^2w'\). Perturb to \(D\ne0\) with
\(v_p(D)\ge1\). Now \(u,v,K_0\) are units. The discriminants
\[\frac{4w'K_0}{u^2},\qquad \frac{D^4+4w'(K_0-v^2D)}{u^2}\] have
valuation one. They remain nonsquares in unramified local extensions at
\(p\), so when \(E\) is a field both quadratics are irreducible over
\(E\). Their difference and common leading coefficient show that they
are distinct and cannot share a root, since \(D\ne0\).

Use weak approximation in the affine spaces of direction parameters for
the two operations, with the indicated open local conditions. Both
rational normalized operations are continuous where their quadratic
denominators are nonzero. This chooses one pair of rational directions
for all the stated local conditions simultaneously; it does not use a
weak-approximation assertion on an arbitrary fiber. The full support and
the nonzero \(G_2\) are kept as open conditions. Primes of new
denominators still have to be considered. At an odd \(p\nmid uv\),
either \(E\) splits, or it is unramified. In the latter case let
\[m=v_p(w),\quad d=v_p(D),\quad k=v_p(K_0)=\min(4m,0).\] Cancellation at
equal valuations would force \(-v/u\) square and thus splitting.
Normhood is equivalent to even valuation. If \(m\) is even, take \(b\)
of sufficiently negative valuation so \(-wb^2\) dominates. For odd
\(m\), take \(b=0\) when \(d>k\) or when \(d<k\) and \(d\) is even. In
the remaining cases \(d<k\) odd or \(d=k<0\), take \(b\) a unit; the
first expression has dominant valuation \(2d\) and the second \(k\).
Finally \(d=k=0\) implies \(m>0\); avoid the single linear root of the
first numerator modulo \(p\), while the second is automatically a unit.
These cases include negative valuations and prove the simultaneous local
norm assertion for every new denominator prime as well. \(\square\)

\textbf{Lemma 7.3 (one common global parameter and the final two
gates).} For the prepared point there is a common rational \(b\) such
that \(f_1(b),f_2(b)\) are individually nonzero global norms. Two
further reversible \(J,I\) operations then reach coordinate \(4\) equal
to zero.

\emph{Proof.} If \(E\) splits, choose any rational \(b\) avoiding the
roots. Otherwise the two distinct irreducible quadratics remain
irreducible over \(E\) by Lemma 7.2. The separable quartic defines the
Châtelet surface \[N_E(Z)=f_1(b)f_2(b).\] For a smooth proper model, the
Brauer group modulo the constant group is generated by the two factor
classes \((\Delta,f_i)\) where \(\Delta=-v/u\). In the usual residue
calculation on the conic fibration, a class from the base may ramify
only at a degeneration point and the only permitted residue is the
character of the quadratic component extension; subtracting these two
factor classes removes the residues, including at infinity since the
factor degrees are even. This is the standard Brauer computation for a
product of distinct irreducible quadratics. Lemma 7.2 supplies local
parameters where both factors are individually nonzero norms, so the two
invariants vanish at every place. To obtain an adelic point, at almost
all places use one fixed rational \(b\) avoiding all roots; the factor
values are units in the unramified norm group. At the remaining finite
places use the locally selected points.

Apply the theorem of Colliot-Thélène, Sansuc and Swinnerton-Dyer on weak
approximation with the Brauer--Manin obstruction for Châtelet surfaces
(separable cubic or quartic case), approximating at the real and dyadic
places and at all primes of ramification, coefficients, leading
coefficients and resultant. It yields one rational \(b\) with product a
global norm and keeps each factor nonzero and individually a norm at
those places. At every other nonsplit prime, if \(b\) is nonintegral,
both valuations are even by the leading term; if \(b\) is integral the
resultant is a unit and so at least one factor is a unit norm, while the
other must be a norm because their product is. Split primes impose no
condition. The cyclic Hasse norm theorem applied separately to each
factor now gives two global norm representations at the \emph{same}
\(b\). This is stronger than a Hasse-principle assertion for the
product.

Put \[U(A,B)=u\left(A+\frac{w^2}{2u}\right)^2
          +v\left(B+\frac{u^2}{2v}\right)^2-K_0.\] The two norms yield
rational points respectively on \[U(A',B')+wb^2+D^2b+v^2D=0,\qquad
U(A'',B'')+wb^2=0.\] They are smooth affine conics, not lines, because
the norm values are nonzero. First vary \(A,B,b_0\mapsto b\) in \(J\),
then vary \(A,B,D\mapsto0\) in \(I\). At each step the gradient in the
varying \(B\) direction is nonzero at the previous chosen point; the
affine tangent restriction is therefore not identically zero on the new
conic. Choose points avoiding this restriction and, after the first
operation, also \(G_2=0\) (a proper linear restriction in \(B\)). The
resulting differences give genuinely reversible reflections by the
initial identity. The last point has \(x_4=0\). \(\square\)

The three lemmas supply the fixed reversible word \(C,J,K,J,I\). Reverse
it, starting from the common zero-layer direction families at \(x_4=0\),
using the four fixed-support polynomial gates and the homogeneous true
center \[(a s^2,b s^2,s^3,-a^2b-b^2s-e^2f-f^2a,0,e s^2,f s^2).\] Every
operation is polynomial and homogeneous in the relevant scaling, and the
involution identities give back the original direction nontrivially.
Taking integral representatives only changes overall nonzero scales, and
the fixed inverse rotation restores order. Thus we have a finite family
of true integer polynomial directions, not a target-dependent collection
of formulas. The common simultaneous-divisibility lemma gives the
asserted exact integer cover. The earlier explicit realization uses four
terminal direction maps and four composite direction maps with at most
\(22\) inputs, with cyclic rotations; this is not a size estimate for
the final exact quotient maps.

\textbf{Standard arithmetic references.} J.-L. Colliot-Thélène, J.-J.
Sansuc and H. P. F. Swinnerton-Dyer, \emph{Intersections of two quadrics
and Châtelet surfaces II}, J. reine angew. Math. \textbf{374} (1987),
72--168 (\url{https://geodesic.mathdoc.fr/item/JRAM_1987__374_152896/}),
weak approximation modulo Brauer--Manin obstruction. See also the
explicit modern statement and Brauer description in M. Nakahara and S.
Roven, arXiv:2206.10556, §§1 and 3
(\url{https://arxiv.org/pdf/2206.10556}). The cyclic Hasse norm theorem
is used in its quadratic case, and Grechuk's public
simultaneous-divisibility theorem at exponent one as in the common
division lemma.

\section{Nine variables: an independent direction proof from a fixed
preparation
word}\label{nine-variables-an-independent-direction-proof-from-a-fixed-preparation-word}

The following direction proof deliberately requires less than the
earlier exact twenty-one-chart construction. In particular it needs
neither square-free values nor terminal prime generation or the large
exponent tables. It uses a bounded word of reversible rational
coordinate changes, verifies the local requirements at a rational cut,
and returns by polynomial direction gates. The common
simultaneous-divisibility lemma then gives exact integer coverage.

Put \(F(X)=\sum_{i\bmod9}x_i^2x_{i+1}\), \(G_i=x_{i-1}^2+2x_ix_{i+1}\).
For a vector \(z\) supported in an independent set define
\[q_X(z)=\sum_i x_{i+1}z_i^2,\qquad L_X(z)=G(X)\cdot z.\] When \(z=e_i\)
and \(v=e_j\) or \(e_j+M e_h\) have disjoint independent total support,
set
\[A=q_X(z),\quad C=q_X(v),\quad B=L_X(z),\quad J_0=L_X(v),\quad \Phi=CB^2+AJ_0^2.\]
For a rational parameter \(t\), put
\[\begin{gathered}K=1+ACt^2,\quad k=-tJ_0-BCt^2,\\ j_0=t(BK+Ak)=t(B-AtJ_0),\quad
P=KX+kz+j_0v.\end{gathered}\] Direct expansion gives
\(K(Bk+J_0j_0)+Ak^2+Cj_0^2=0\) and \(F(P)=K^3F(X)\). When \(K\ne0\), the
normalized map \(g_t(X)=P/K\) preserves the outer coordinates, hence
\(A,C\). With \(\alpha=k/K,\ \gamma=j_0/K\) its new gradient entries are
\[B'=\frac{(1-ACt^2)B-2AtJ_0}{K},\qquad
J_0'=\frac{(1-ACt^2)J_0+2CtB}{K}.\] Substitution of \(-t\) and these
entries gives \(\alpha'=-\alpha,\gamma'=-\gamma\). Thus \(g_{-t}\) is
its exact rational inverse, also in the cases \(A=0\) or \(C=0\).
Scaling \(X\) by \(\lambda\ne0\) and \(t\) by \(1/\lambda\) multiplies
\(P\) by \(\lambda\) and leaves \(K\) unchanged.

We use the following finite list of normal modes, where a third index
indicates the additional coefficient \(M\): \[\begin{gathered}
(0,5),(1,4),(1,5),(1,6),(1,7),(1,8),(2,5),(2,8),(3,5),(3,8),
(4,8),(5,8),(6,8),\\
(0,2;5),(0,3;5),(1,3;5),(2,4;8),(2,6;8),(3,6;8),(4,6;8),\\ (4,7;1),(5,7;1).
\end{gathered}\] The extra mode \((2,8;5)\) is used only during generic
preparation. All 23 support masks are independent. For every such
support \(S\) there exists an \(i\in R=\{0,2,6\}\) with \(i-1\in S\) and
\(i+1\notin S\) (indices modulo \(9\)). This finite assertion is checked
directly on the list, with counts \(10,7,6\) according to the least
eligible \(i=0,2,6\).

\subsection{9.1. Finite preparation data}\label{finite-preparation-data}

Two finite certificates used below are included in Supplement A.2. We
give their exact hypotheses, finite formulas and results here.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  The smooth projective local orbits for \(p=2,3,5\) are computed by
  normalizing the first nonzero coordinate to \(1\). For each normal
  mode set \(M=0\), try every \(t\in\mathbb F_p^\times\) with \(K\ne0\),
  apply \(P/K\), and normalize again. Breadth-first search from the base
  direction \[b_2=b_3=(0,1,0,1,0,1,0,1,0),\quad
   b_5=(1,1,0,1,4,0,0,1,0)\] gives respectively \(255,3279,97656\)
  projective states, each at distance at most \(5\). Exhaustively
  enumerating the normalized projective zeros gives respectively
  \(255,3280,97656\) states, of which only the remaining single state at
  \(3\) is singular. The latter is the all-one residue direction and
  already has full unit support. The tests are entirely finite, using
  the displayed update formulas and the mode list, and do not depend on
  testing integer solutions of large height. Reversibility makes a
  breadth-first path traversable in either direction.
\item
  A joint nonempty algebraic open for the direction steps is certified
  as follows. For a fixed mode \(S\) consider the coordinate polynomials
  \(P_i(t)\) (degree at most two). For \(i\notin S\) one has exactly
  \(P_i=Kx_i\). Define \(\widehat P_i=P_i/K\) for these indices and
  \(\widehat P_i=P_i\) otherwise, \emph{by the exact polynomial
  expression}, not by evaluating a quotient at a root of \(K\). Impose
  the following nonvanishing conditions on the source and \(M\): all
  coordinate and gradient values nonzero; \(AC\Phi\ne0\); each pair of
  the normalized coordinate polynomials has no common projective zero,
  using its declared degree \(0\) or \(2\). No common projective zero is
  an open condition by the resultant or the closed projection from
  \(\mathbb P^1\). The following single rational true point certifies
  the simultaneous open for all 23 modes:
  \[X_\star=(-1400,-1078,1100,-800,-3100,500,600,-158,900).\] Fix
  \(M=0\) for each pair and \(M=1\) for each triple. These are finitely
  many open conditions on \(X\) alone, with the very same \(X_\star\)
  witnessing their common intersection. The independent exact checker in
  Supplement A.2 verifies all \(36\) coordinate-pair tests per mode, all
  declared degrees and the nonzero \(AC,\Phi\); it also verifies the two
  stronger gradient-group tests from the earlier preparation data, for
  \(23\cdot38=874\) total groups, though these two additional groups are
  unnecessary for the present direction proof. An independent
  finite-field checker verifies the same coordinate and gradient open on
  the 22 normal modes over \(\mathbb F_{65537}\) at
  \[(65101,6613,42705,30005,10586,4398,3968,23798,23983),\] with \(836\)
  groups and their infinity checks. In that checker each group is
  divided by its structurally forced common power of \(K\); every
  resulting gcd is \(1\). Exact degree checks are included. These
  certificates show that the necessary open is actually nonempty, not a
  conjectural generic condition.
\end{enumerate}

We shall also require
\[\Lambda=\sum_{i\in R}\frac{Y_{i-1}^4}{4Y_{i+1}}-Y_7^2Y_8\ne0.\] For
example \((-14,-7,11,-8,-31,5,6,-2,9)\) is a true point with
\(\Lambda=189718/(-448)\ne0\). The characteristic-zero projective
hypersurface is smooth: a zero coordinate at a zero of the gradient
forces all coordinates zero by backward propagation, whereas all-nonzero
zero-gradient coordinates would give \(1=(-2)^9\). Hence its affine cone
is geometrically irreducible (two positive-degree projective
hypersurface components would meet in a singular locus). Nonempty
algebraic opens therefore have nonempty intersection.

\subsection{9.2. One preparatory word works for all
primes}\label{one-preparatory-word-works-for-all-primes}

Start with any primitive full-support integral point. Rotate it so
\(x_8\) and \(x_1\) have opposite signs, possible because the step-two
cycle traverses all nine positions and the signs are mixed. The real
relative sign will be maintained by using two successive slots of each
mode. At full support \(A\ne0\), and \(M\) can be chosen with \(C\ne0\).
As \(|t|\to\infty\), the two-direction normalized update tends to
\(X-(B/A)z-(J_0/C)v\), an involution on the fiber. Two updates of the
same mode, with the same \(M\), and sufficiently large parameters
therefore restore every original real sign, up to the harmless common
scale. The second parameter may satisfy an arbitrary finite set of
congruences, since an arithmetic progression has arbitrarily large
members. In particular it acts trivially at the primes just treated by
the first slot. All finite algebraic nonvanishing restrictions can be
maintained by avoiding finitely many parameter roots; a nontrivial first
operation and a possible idle second operation give nonidentity of the
relevant remaining polynomials.

Here is the common arithmetic rule for a genuine slot. If at a prime
\(p\) dividing \(K\) also \(k\) vanishes, then \(\Phi\equiv0\pmod p\)
(substitute \(ACt^2=-1\) into \(k\) and square). Thus, once \(\Phi\ne0\)
as an integer, its prime factors can be prevented from dividing \(K\) by
choosing \(t=0\) there or, at an active prime, by using one of the
required actions with \(K\) a local unit. Include also the prime
divisors of \(M\) in a triple, the source coordinates, the old marked
primes, and the small primes \(2,3,5,19\): at inactive primes in this
list set \(t=0\); at active ones require \(K\) a unit. All congruences
are compatible prime by prime. Then \(\gcd(k,K)=1\), and \(P\) remains
primitive: outside \(p\mid K\) use local invertibility, and at a prime
dividing \(K\) use \(P\equiv k(z+Atv)\), whose support entries are units
(\(A,t,M\) are units for the indicated entries). All new such primes
therefore have exactly the \emph{support pattern modulo \(p\)} of \(S\),
without any condition on their higher depth. Mark these primes and
require subsequent \(t=0\) there; the pattern is preserved. This
argument imposes no square-free requirement on \(K\). A harmless idle
witness is \(t=0,M=0\).

First spread nonzero gradients along the connected tree of ordinary
pairs \[(0,5),(5,1),(5,2),(5,3),(5,8),(1,4),(1,6),(1,7).\] Use reverse
order to gather at the root and forward order to spread. If the source
gradient is nonzero and the destination gradient vanishes, the
derivative of the latter along the ordinary two-direction change is
nonzero (the successor coefficient and the source gradient are nonzero);
also \(\Phi\) is nonzero. Previously nonzero gradients are preserved by
avoiding finitely many roots. Each pair is used twice, with the second
slot for real compensation. If the desired pair already has nonzero
gradients, both can be idle. There are 32 slots.

Next use the eight generic modes
\[(0,2;5),(0,3;5),(2,4;8),(2,6;8),(2,8;5),(1,3;5),(4,7;1),(5,7;1),\]
each with two slots. With \(M=0\), multiplying each row of the eight
infinitesimal directions by its nonzero gradient entry gives the
weighted incidence columns of a tree, of rank eight. Hence the rational
composition is dominant on the eight-dimensional hypersurface. For a
triple, \(\Phi\) as a polynomial in \(M\) has nonzero linear coefficient
\(2A G_jG_h\) when gradients and coordinates are nonzero; thus a nonzero
suitable \(M\) is available. We can choose all parameters to enter the
joint algebraic open in 9.1(b), also with \(\Lambda\ne0\). Indeed its
pullback under the dominant composition is a nonempty open: choose
variables successively, at each step preserving nonidentity of a
defining nonzero polynomial in the remaining variables. Each allowed CRT
progression is infinite, and so contains choices outside finitely many
roots, with the necessary real magnitude. The initial steps may create a
finite set of new uncontrolled bad primes, which will simply be included
in the next stage; all marked supports are already retained.

At the resulting point choose one new guard prime \(p_0\) avoiding all
nonzero coordinate, gradient and open-condition certificates, and the
finitely many old primes and denominators. At each later mode choose
\(M\equiv1\pmod {p_0}\) for a triple and \(t\equiv0\pmod {p_0}\). This
retains the same prepared residue at the guard prime; in particular the
relevant pairwise resultant conditions, \(AC,\Phi\), and \(\Lambda\ne0\)
are certified for the actual source and chosen \(M\) at every subsequent
slot. It also preserves full support and nonzero gradients over
\(\mathbb Q\).

It remains to make an appropriate local support pattern at the ordinary
unmarked primes. The set of such primes dividing one of the prepared
coordinates is finite. At each odd prime \(p\ge7\) not already
full-support modulo \(p\), choose a zero coordinate \(k\) whose
predecessor \(k-1\) is a unit (such a place exists in any nonzero cyclic
residue vector having a zero). In the usual case take
\(z=e_{k-2},v=e_k\); the mode occurs in the list (set \(M=0\) at this
prime if a triple). Here \(A=x_{k-1}\) and \(J_0=G_k=x_{k-1}^2\) are
units. The new direction coordinate is \(t(B-AtJ_0)\), nonzero for all
but at most one nonzero \(t\); \(K\) excludes at most two nonzero
values, as does the numerator of the old base coordinate if that
coordinate was a unit (its constant term is the old unit). Thus at most
five nonzero values are excluded, fewer than \(p-1\). All other units
remain units. The only missing distance-two mode is \((0,7)\) when
\(k=0\). If \(x_2\) is not already a unit, first use \((0,2;5)\) with
\(M=0\), making \(x_2\) a unit or already completing \(x_0\); this is
possible since the base gradient \(G_0=x_8^2\) is a unit and the new
direction numerator is a nonzero linear or quadratic in \(t\). If
\(x_0\) is still zero, use the mode \((0,3;5)\) with \(M=0\) in the
reverse two-axis orientation (swapping the two axes changes the sign of
\(t\)). As \(x_2\) is a unit, either the new base coefficient \(x_4\) is
a unit and the preceding argument applies, or \(x_4=0\) and its gradient
\(G_3\) is a unit. In both cases the new coordinate \(x_0\) can be made
a unit, retaining previous units. These two modes occur in the stated
order in the same round. Every ordinary prime therefore needs at most
eight rounds to fill all zeros. The \(19\)-stationary branch, if
encountered, already has all coordinates units. At \(2,3,5\) follow one
of the breadth-first paths in 9.1(a), one edge per round, with \(M=0\)
at that prime. The singular branch at \(3\) already has all coordinates
units. No stationary gradient-depth preparation is required here.

For rigor, new unmarked primes creating two simultaneous zeros cannot
accumulate. After choosing the actual \(M\) in a mode, the fixed guard
prime ensures the pairwise resultants of the normalized coordinate
polynomials over \(\mathbb Z[t]\) are nonzero. Only finitely many primes
divide them. At every such prime not being treated at this slot, impose
\(t=0\) (and at every old mark retain \(t=0\)). At all other unmarked
primes not dividing \(K\), the normalized coordinate pairs cannot both
vanish, since their resultant is a unit. Primes dividing \(K\) are
handled by the marked-support rule. When choosing \(M\), use CRT to make
it zero at active local primes for a triple and one at \(p_0\); after
\(M\) is chosen, the finitely many additional prime factors of
\(M,\Phi\) and the resultants are known, and the local rule for \(t\)
applies. At an active prime \(K\) is a unit by construction, so
including the additional factors cannot create a conflict. All actual
chosen parameters can be nonzero with \(K\ne0\) and sufficiently large
for real compensation; no squarefree-value theorem is needed.

In each round assign each ordinary active prime one appropriate filling
move (or the two stated moves), and each small active prime its next
local step. The same mode can serve arbitrarily many primes using CRT.
The first slot acts locally as specified; the second is locally idle and
can be used to preserve the real relative sign. Directions over
projective residue classes translate to actual parameters by the scaling
rule \(t\mapsto t/\lambda\) when the representative has scale
\(\lambda\); the actual state after a preceding slot is used. Twelve
repetitions of the 22 normal modes, each with two slots, therefore
suffice. The total fixed word has \(32+16+12\cdot44=576\) slots. The
earlier 580-slot declaration adds four optional sign-bridge slots, which
here may all be idle because of the initial rotation. After the word the
\emph{same} rational point \(Y\) has full support and nonzero \(G_R\)
over \(\mathbb Q\), its \(Y_8,Y_1\) have opposite signs,
\(\Lambda\ne0\), and each odd prime is either marked with an allowed
support, unmarked with at most one zero, or one of the specified smooth
small-prime bases. This conclusion is deliberately weaker than the
exact-depth preparation used for the earlier large exact atlas and is
sufficient for the direction proof.

\subsection{9.3. The cut and reversal}\label{the-cut-and-reversal}

Fix that prepared point \(Y\). Keep its exterior coordinates outside
\(I=\{0,2,4,6\}\) unchanged and set the new \(P_4=0\). The three
remaining free coordinates \(z_i\) (\(i\in R=\{0,2,6\}\)) then satisfy
\[\sum_{i\in R}(Y_{i+1}z_i^2+Y_{i-1}^2z_i)+Y_7^2Y_8=0.\] Its
completed-square right side is precisely \(\Lambda\ne0\), its ternary
diagonal part has rank three, and the homogeneous quadric has rank four.
At the real place there is a point: if the form is definite, the
opposite signs of \(Y_8\) and \(Y_1\) ensure the right-hand side has the
sign of that form; otherwise the form represents every real value.

For a marked prime, the support assertion in 9.1 gives an \(i\in R\)
with \(i-1\in S,i+1\notin S\). The linear coefficient is a unit and the
quadratic coefficient is zero modulo \(p\); linear solution and Hensel
yield a local cut point. At any odd unmarked prime with at most one
zero, either all retained quadratic coefficients are units, so a
nondegenerate ternary finite-field quadratic form represents every value
smoothly (including the zero value by a nonzero isotropic vector), or a
zero quadratic coefficient has a unit linear coefficient because the
preceding coordinate is distinct and not zero. Again Hensel. A
stationary class at \(3,19\) has all coordinates units. At the smooth
\(2/3\) base, coordinate \(4\) is already zero modulo \(p\) and the
derivative in the retained coordinate \(2\) is a unit. At the \(5\) base
choose \(z_0=z_2=z_6=0\) modulo \(5\); this solves the equation with
unit derivative in coordinate \(2\). Multiplication by a local unit
preserves these conclusions.

Hasse--Minkowski gives a rational isotropic vector in the homogenized
nondegenerate rank-four form, since all local affine points exist. A
rational hyperbolic pair gives a null-vector parametrization avoiding
the homogenizing coordinate zero, so an affine rational cut point
exists. The smooth affine quadric with a rational point admits a
rational parametrization by lines; its rational points are not confined
to a proper hyperplane. The affine linear form \(L_Y(P-Y)\) is
nonconstant because \(G_R(Y)\) is not all zero. We may thus choose \(P\)
with \(L_Y(P-Y)\ne0\). The difference \(h=P-Y\) has independent support
\(I\) and, because both points are true, \[q_Y(h)=-L_Y(h)\ne0.\] The
independent-support reflection is genuinely reversible and reaches a
point with coordinate \(4\) zero.

Finally reverse the fixed word using unrestricted polynomial direction
gates. In a fixed mode replace a rational \(t\) by \(s/d\) and define
\[K_d=d^2+ACs^2,\qquad k_d=-sdJ_0-BCs^2,\]
\[P_{s,d}(X)=dK_dX+d k_dz+s(BK_d+A k_d)v.\] This is an integer
polynomial in its arguments and is \(d^3P(X,s/d)\) on the open
\(d\ne0\). Hence the cubic zero identity holds for all parameter values,
including \(d=0\). For integral \(t\) on the original forward raw step,
its reverse at \(Y=P(X,t)\) with \((s,d)=(-t,K)\) gives exactly \(K^5X\)
by the inverse and scaling identities above. More general rational
auxiliary values are cleared by fixed-degree homogenization and
compensated by the same scaling identity. The coefficient \(M\) of the
third direction is a free integer parameter in the reverse mode; it can
also be homogenized if necessary. Thus from the common zero-layer maps,
first reverse the cut and then apply the finite reverse word, finally
undo the fixed initial rotation. Each stage is a fixed true integer
polynomial operation; for every original true point the inverse witness
attains a nonzero integer multiple. The common simultaneous-divisibility
lemma gives a finite cover of all ordered integer solutions at their
exact values.

\subsection{Supplement A.2: reproducible finite
data}\label{supplement-a.2-reproducible-finite-data}

The supplement contains the actual mode and full ordered-word data
(recursive tree, generic tree, twelve normal rounds; the 576-word
compact JSON is identified by its SHA-256 in the supplementary
certificate), the optional four-slot bridge, and the following
independent checks: \texttt{check\_finite.cjs} with its log for the
local projective BFS and 23 mask conditions; \texttt{check\_guards.py}
with its log for the exact rational nonempty-open witness and all 874
groups; the independent prime-65537 checker and log for the 836 normal
groups; and an elementary exact reverse-word/involution verifier. These
checks certify precisely the finite assertions used above. They require
neither the terminal prime-supply tables nor any of the old large
exponent-column caches. The older exact twenty-one-chart construction
and its proof can be supplied separately as a stronger but much larger
implementation, and its actual performance must not be inferred from
this existence proof.

\section{Explicit formula constructions and their verification
status}\label{explicit-formula-constructions-and-their-verification-status}

The mathematical theorem proved above concerns finite exact coverage.
The proof produces finite direction families and uses a general quotient
theorem; the sizes and computational structures of the resulting
quotient families are separate mathematical questions. To avoid
conflating the two, the accompanying catalogue reports each arity with
three kinds of claims: a proof of ordinary finite existence; a
materialized formula family and its proven domain of coverage; and a
practical inverse or other computational evidence. A chart means one
fixed map built from additions, subtractions, multiplications, integral
constants, and independent integer inputs. Fixed divisions are allowed
only when eliminated at the coefficient level. The operation that
recovers parameters from an input solution may use exact arithmetic, but
the forward map has no input-dependent division or screening. A
mathematically finite enumeration for an inverse is not a guarantee of
practical runtime.

\subsection{Direction and integer transport as a common construction
interface}\label{direction-and-integer-transport-as-a-common-construction-interface}

For all arities, the independent-support and endpoint-zero maps given
earlier are completely specified by the cyclic index set. Their finite
list can be generated for each fixed n.~The secant-polynomial map
combines their directions, and all coefficients of the resulting maps
are integral. For the low odd arities the explicitly described
preparations provide additional direction families. Applying the cited
simultaneous-divisibility theorem ensures existence of an exact quotient
family for every direction map; the manuscript does not label these
quotient families as practically instantiated unless a concrete fixed
formula or reproducible generator has actually been built and verified.

The following categories are distinguished when reporting
implementations:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A polynomial direction graph: true on unrestricted inputs, but its
  target may be attained only up to a nonzero scale.
\item
  An exact chart on a certified subdomain: a fixed integral graph whose
  inverse construction returns the original target in the stated
  subdomain.
\item
  A full exact atlas: finitely many actual graphs or a fully specified
  finite generation rule with proof that every original integer solution
  is covered. Formula size may still exceed the practical target.
\item
  An optimized practical atlas: a full exact atlas satisfying the
  adopted size targets and having a practical inverse that is documented
  with correct limits.
\end{enumerate}

These distinctions are reflected in the accompanying source inventory,
actual inverse receipts, and mathematical proofs. In particular the
finite existence theorem is not inferred from computational counts.

\newpage
\subsection{Status summary at manuscript
preparation}\label{status-summary-at-manuscript-preparation}

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Arity & Finite exact existence & Explicit construction status \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
4 & proved & uniform direction family; quotient existence \\
5 & proved & direction; 22 charts on one exact subdomain \\
6 & proved & 34 fixed charts \\
7 & proved & direction and exact subdomains \\
8 & proved & 18 fixed charts \\
9 & proved & 21 fixed charts; large \\
10 & proved & 38 charts; 8 E labels suffice \\
11--19 & proved & 337 fixed charts \\
≥20 & proved & finite executable generator \\
\end{longtable}

The four-variable case is included in the uniform even direction
construction and the exact quotient existence argument; a separate
materialized exact catalogue is not claimed here. The five-variable
proof constructs fixed degree-86 directions and exact subfamilies; the
six-variable case now has a complete 34-chart exact catalogue; the
seven-variable proof has eight frozen direction maps and multiple exact
subdomains. The five- and seven-variable exact all-target catalogues remain to be
materialized. At the final author-review cutoff, a further complete
ordered subdomain of the five-variable equation is available:
\(x_3=-x_0\). Its fixed 22-chart construction uses
31 independent integer parameters per chart, with at most 1130 total
arithmetic-DAG nodes (including inputs and constants). The exact
subdomain argument and independent forward and original-value checks
do not give a uniform time bound for its principal-ideal inverse;
three of these charts cover the zero boundary. This is not a complete
five-variable atlas.

For six variables, a complete parametrization has now been constructed
using 34 fixed integer-coefficient polynomial maps: 28 principal maps,
four simultaneous-zero branches, and two plane maps. The family
covers all ordered integer solutions and comes with a finite
original-value inverse method. The two principal types each use 122
integer input positions; their current maximum arithmetic-operation
counts are 73,240 and 73,084, respectively, over the 28 principal maps.
The ordinary forward and reverse proof, with its stated external
theorems, and the actual circuits have been independently checked.
Future work will reduce computational size, improve inversion efficiency,
and complete formal verification of this catalogue.

For eight variables, 18 fixed charts and an inverse
registry have been verified with exact targets and bounded timing. For
nine variables, the 21-map atlas combines 20 historical full-support
labels (about 5.336 million effective free integer parameters per label)
with the newer complete zero-layer chart (913 parameters, 3693
arithmetic nodes, 4609 total nodes); the 900 cone axes for that zero
chart were independently regenerated. The ordinary coverage argument is
distinct from the practical size. For ten variables, 38 actual chart
labels are supplied, including 16 historical DAGs and 22 additions. The
eight historical E labels with cyclic rotations suffice in the ordinary
coverage argument; newer dispatch charts have certified conditional
domains, not an independently proven universal practical inverse.

For arities eleven through nineteen, the respective frozen catalogues
contain 31, 14, 37, 6, 41, 10, 49, 94 and 55 charts. All 337 arithmetic
graphs have been reconstructed from original construction sources and
labels. The ordinary same-target reverse arguments invoke finite support
gates, local prime-power certificates, quadratic isotropy and weak
approximation, primes represented by primitive definite binary quadratic
forms, and exact CRT and Bézout reconstruction. The historical ordinary
covering argument also uses finite routing and source-guard certificates
that are not all reproduced in this compact supplement. Hence
independent verification of the full exact coverage of these particular
catalogues from the supplied compact source alone remains incomplete;
the all-arity existence theorem is proved separately above.

For each fixed arity at least twenty, a conservative finite executable
generation rule enumerates the prime-power stationary spectrum of the
cyclic determinant, two cut positions, and predetermined support gates.
Ordinary proof of exact reverse uses local conditions and one auxiliary
prime on the same target. Each resulting chart is an integral polynomial
map; the independent ordinary audit verifies exact original coordinates
and scale, without terminal gcd division. The conservative literal-ray
construction may exceed the practical size limits substantially. Neither
the older compact candidate nor uniform practical time or chart bounds
are asserted from these results. Subsequent exact-integer prototype
checks at this cutoff also use a common compact chart-construction
method in the normalized critical-content-three stratum: actual ordered
targets at arities 27, 45, 54 and 72 were recovered by full arbitrary-
precision integer parameter construction and forward evaluation,
with individual witnessed graphs of at most 9995 total nodes and
474 parameters. These checks include marked and unmarked targets,
odd-coordinate half-cut normalization, a vanishing nonpivot cut
coordinate, and fixed-slope prime selection. They are subdomain and
specific-target evidence, not a proof that this compact generator
covers every target or meets such bounds for every arity.

The table is a statement of actual research evidence, not a proof by
enumeration. The ordinary theorem remains valid independently of the
practical size of formula charts. Subsequent stages target the remaining
materialization, full inverse and optimization tasks.

\subsection{Formal verification}\label{formal-verification}

A companion Lean project records the formalized algebraic identities and
finite certificates. The currently frozen source candidate has 43
primary modules, with 303 recorded declaration-level historical audits
and 35 local dependency edges; the complete 43-module core has now been
rebuilt from independently retrieved original bytes in a fresh native
Lean 4.33.1 project: 43 compiled modules, all 303 expected explicit
axiom audits confirmed, zero failed or blocked modules. All five
separate historical Lean 4.33.1 modules also passed fresh single-module
compilation, with 153 additional explicit axiom-audit occurrences (three
after a single increased memory-cap retry). In total, 48 source builds
and 456 audit occurrences passed; occurrences from different historical
modules are not necessarily distinct theorems. The separate 4.35.0 K512
retains its historical verified status and is not counted here. The
audit is not a full formalization of the all-target exact quotient
theorem. Five isolated historical Lean 4.33.1 projects and one separate
Lean 4.35.0 forward identity library are distinguished from the core.
Among the core modules, the extended common project of nineteen
order-linked modules has now actually compiled natively in Lean 4.33.1,
with 132 distinct audited declarations (only the standard foundational
axioms). It verifies the concrete finite direction maps for all even
arities and for odd arities at least eleven under the stated Meyer-type
law. Every input is unrestricted, two groups of \(n\) free coordinates
and one overall scale, with at most \(Z+nZ^2\) direction codes where
\(Z=2^n+n\); these are ordinary syntax counts, not a final
quotient-chart count. The even and odd direction statements recover a
nonzero integer multiple of each nonzero ordered integer target,
including nonprimitive targets; zero is included by a separate
specialization. This verifies, among other things, the cyclic polynomial
and polarization identities, the even rational cut for all nonzero
rational zeros, the actual rotated sign-window construction for odd
arities, the exact eleven-variable degenerate-center identity, and the
final quotient transport under precise stated external hypotheses. The
odd rational direction theorem uses an explicit affine quadratic
isotropy hypothesis corresponding to Meyer's theorem; the abstract
finite exact quotient atlas theorem uses the simultaneous-divisibility
identities and their covering property as explicit hypotheses. It is
therefore important not to describe these conditional formal interfaces
as a full independent Lean proof of the cited external results. The
exceptional arities have separate historical local modules and finite
certificates. Their full ordinary proofs are given above; complete
formalization, the remaining materialized exact atlas definitions and
their global source-level coverage are continuing work. A further
isolated six-variable algebraic development has ten independently
compiled Lean 4.33.1 source modules and 43 explicit audit occurrences,
including a constructed fraction field and physical-map transport.
Its remaining source bindings and splitting-extension input are
explicit obligations. These modules are not part of the frozen
48-build release baseline counted above, and do not prove an
all-target six-variable atlas.

Reported historical statements and certificates must be mapped to the
final physical source version before a new count is assigned. We avoid
combining a number of checked proof declarations, a number of finite
table slots, and a number of computed original-value examples into a
single completion percentage.

\section{Planned extensions}\label{planned-extensions}

Version 1 emphasizes the all-arity ordinary existence theorem together
with the actual constructions that have been completed and independently
verified. In the next version we aim to complete the remaining concrete
five- and seven-variable concrete covering constructions and close the
outstanding formal proof obligations. A subsequent version will
concentrate on the size and practical complexity of the actual formula
atlas. The longer-term natural extension is to replace the single cyclic
successor by a larger fixed shift, retaining exact unrestricted integer
coverage as the primary mathematical requirement.

\section{Availability and
reproducibility}\label{availability-and-reproducibility}

The Lean proof library and mathematical source artefacts are separated
in the companion repository:
\url{https://github.com/mandolin/mandolin-maths-klein-cyclic-lean}. The
six source and finite-certificate archives, their SHA-256 checksums,
precise scope and reproducibility instructions are listed in
\url{https://github.com/mandolin/mandolin-maths-klein-cyclic-lean/tree/main/supplements}.
The bilingual illustrated companion is at
\url{https://mandolin.github.io/mandolin-maths-base/klein/illustrated-proofs.html}
and
\url{https://mandolin.github.io/mandolin-maths-base/zh/klein/illustrated-proofs.html}.
These materials accompany the release of this version; neither numerical
checks nor partial formalization replace the ordinary proof.

\newpage
\section{References}\label{references}

{\small
\begin{itemize}
\tightlist
\item
  M. Wang, \emph{Integer polynomial parametrizations of sums of cubes
  equal to zero}, Hexagon 2612.02838v3, Theorem 80 (direction
  construction and exact quotient transport).
  \url{https://hexagonmath.org/2612.02838v3}.
\item
  B. Grechuk, \emph{Polynomial parametrizations for two classes of
  Diophantine equations}, Hexagon 2610.00569v3, 14 December 2026,
  Theorem 6.1. \url{https://hexagonmath.org/pdf/2610.00569v3\#page=15}.
\item
  B. Grechuk, \emph{A systematic approach to Diophantine equations: open
  problems}, arXiv:2404.08518v13, 24 December 2026, §8.12.
  \url{https://arxiv.org/abs/2404.08518v13}.
\item
  H. Davenport, \emph{Indefinite quadratic forms in many variables},
  Mathematika \textbf{3} (1956), 81--101.
  \url{https://doi.org/10.1112/S0025579300001741}. Historical statement
  of Meyer's theorem in the introduction; the classical theorem is the
  nontrivial rational isotropy assertion in rank at least five.
\item
  J.-L. Colliot-Thélène, J.-J. Sansuc and H. P. F. Swinnerton-Dyer,
  \emph{Intersections of two quadrics and Châtelet surfaces II}, J.
  reine angew. Math. \textbf{374} (1987), 72--168.
  \url{https://geodesic.mathdoc.fr/item/JRAM_1987__374_152896/}.
\item
  M. Nakahara and S. Roven, \emph{Weak approximation on Châtelet
  surfaces}, arXiv:2206.10556. \url{https://arxiv.org/abs/2206.10556}.
\item
  B. Poonen, \emph{Squarefree values of multivariable polynomials}, Duke
  Math. J. \textbf{118} (2003), 353--373. Introduction for the known
  unconditional univariate quadratic case.
  \url{https://math.mit.edu/~poonen/papers/sqfree.pdf}.
\item
  J.-P. Serre, \emph{A Course in Arithmetic}, Graduate Texts in
  Mathematics 7, Springer, 1973, Chapter IV (Hasse--Minkowski theorem).
  \url{https://doi.org/10.1007/978-1-4684-9884-4}.
\item
  D. A. Cox, \emph{Primes of the Form \(x^2+ny^2\): Fermat, Class Field
  Theory, and Complex Multiplication}, 2nd edition, Wiley, 2013, §9
  (ring class fields and primes represented by quadratic forms).
  Relevant where the actual exact construction, rather than the shorter
  direction-only proof, invokes represented primes.
\end{itemize}

Dirichlet's theorem on primes in arithmetic progressions, the
Hasse--Minkowski theorem for quadratic forms over number fields, and the
Hasse norm theorem for cyclic number-field extensions are used by name
in the proof. Additional precise reference locations for specific
construction algorithms are supplied in their respective descriptions
and supplement.

}
\end{document}